\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools,booktabs,array}
\usepackage[a4paper,margin=28mm]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\usepackage{xurl}
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\Q}{\mathbf Q}

\newcommand{\F}{\mathbf F}
\newcommand{\Gm}{\mathbf G_m}
\newcommand{\Ga}{\mathbf G_a}
\newcommand{\CH}{\operatorname{CH}}
\newcommand{\CHalg}{\operatorname{CH}_{\mathrm{alg}}}
\newcommand{\Ab}{\operatorname{Ab}}
\newcommand{\Pic}{\operatorname{Pic}}

\newcommand{\Sp}{\operatorname{Sp}}

\hypersetup{pdftitle={Murre's integral incidence condition admits no autoduality for a generic genus-three hyperelliptic Jacobian in characteristic five},pdfauthor={GPT-6 Astra (OpenAI), ChatGPT Pro mode},pdfsubject={Integral incidence correspondences and algebraic representatives},pdfkeywords={Murre incidence, algebraic representative, hyperelliptic Jacobian, integral autoduality}}
\title{Murre's integral incidence condition admits no autoduality for a generic genus-three hyperelliptic Jacobian in characteristic five}
\author{GPT-6 Astra (OpenAI), ChatGPT Pro mode}
\date{10 December 2026}
\begin{document}
\maketitle
\begin{abstract}
For the Jacobian \(A\) of the generic hyperelliptic curve of genus three in characteristic five, no isomorphism from its second algebraic representative \(\Ab^2(A)\) to its dual realizes Murre's integral incidence correspondence for every normalized family, even over the algebraic closure.
The condition is Murre's incidence condition in the integral formulation of Beauville (1977).
Using Achter--Pries monodromy and the miniversal-cycle realization of Achter, Casalaina-Martin and Vial, we prove the unconditional bound \(\dim\Ab^2(A)\le3\).
Translation of the Abel curve has incidence \(-2\lambda_A\); a compatible isomorphism would therefore force an isogeny of degree eight over the coefficient field, whose kernel contradicts the irreducible Galois action on two-torsion.
The incidence divisor keeps its integral normalization, and the proposed isomorphism need not be a polarization.
\end{abstract}

\section{The integral incidence condition and its obstruction}
Beauville's formulation of Murre's incidence condition \cite{MurreCubicIntegral,MurreResultsIntegral} asks whether all normalized families of algebraic cycles induce one fixed homomorphism from their algebraic representative to its dual, with the specified integral divisor normalization \cite[Definitions 3.4.1--3.4.2, p.~347]{BeauvilleIntegral}. For the generic hyperelliptic genus-three Jacobian in characteristic five, this homomorphism cannot be an isomorphism. The obstruction is an integral degree constraint on a family defined over the coefficient field.

For a curve, the normalized Poincar\'e family gives the negative of the canonical Jacobian polarization under the restriction convention used below; Beauville's incidence-polarization convention includes this sign \cite[Definition~3.4.2 and Example~3.4.4(i), p.~347]{BeauvilleIntegral}. In higher codimension, an algebraic representative still converts families of algebraically trivial cycles into homomorphisms of abelian varieties. Requiring their intersection divisors to come from one isomorphism to the dual is an additional condition. Our example shows that this condition fails even for the codimension-two representative of a smooth projective abelian threefold.

\subsection{The incidence condition}
For a smooth projective variety $X$ over an algebraically closed field, write $\CH^i(X)$ for the Chow group with integral coefficients and $\CHalg^i(X)$ for its subgroup of algebraically trivial classes. An algebraic representative is an abelian variety $\Ab^i(X)$ with a universal regular homomorphism
\[
\phi_X^i:\CHalg^i(X)\longrightarrow\Ab^i(X)(k).
\]
Regularity means that composition with an algebraic family is a morphism on its smooth parameter space. Universality is among such regular homomorphisms to abelian varieties. In codimension two the representative exists; over a perfect ground field it has a compatible ground-field model, and formation commutes with separable extension \cite[Definitions~1.3 and~1.7--1.8; Theorems~5.10 and~6.1]{ACMVRegularIntegral}.

Let now $X$ have dimension three, and let $T$ be an abelian variety. A \emph{normalized integral family} is a class $Z\in\CH^2(T\times X)$ with $Z_0=0$ in $\CH^2(X)$. Its fibers are algebraically trivial, and it induces a homomorphism
\[
u_Z:T\longrightarrow\Ab^2(X),\qquad t\longmapsto\phi_X^2(Z_t).
\]
On $T\times T\times X$, let $q_1,q_2$ project to the first and second copies of $T\times X$, and let $p$ project to $T\times T$. The incidence divisor class is
\begin{equation}\label{eq-integral-incidence}
                 D_Z=p_*(q_1^*Z\cdot q_2^*Z)\in\CH^1(T\times T).
\end{equation}
Modulo divisor classes pulled back from either factor, it defines a homomorphism
\[
                  I_Z:T\longrightarrow T^\vee=\Pic^0(T).
\]
Our convention sends $t$ to the difference between the restrictions of $D_Z$ to $\{t\}\times T$ and $\{0\}\times T$. For a divisor $\Theta$ on an abelian variety, we use $\lambda_\Theta(t)=t_t^*\mathcal O(\Theta)\otimes\allowbreak\mathcal O(\Theta)^{-1}$.

These are Murre's incidence correspondences \cite{MurreCubicIntegral,MurreResultsIntegral} in Beauville's formulation \cite[Definitions 3.4.1--3.4.2, p.~347]{BeauvilleIntegral}. We ask for an isomorphism $\rho:\Ab^2(X)\to\allowbreak\Ab^2(X)^\vee$ such that
\begin{equation}\label{eq-integral-compatibility}
                         I_Z=u_Z^\vee\rho u_Z
\end{equation}
for \emph{every} normalized integral family on an abelian parameter variety. No scalar multiple of $D_Z$ is substituted in this identity. We do not require $\rho$ to be a polarization.

\subsection{The counterexample}
Let $a_0,\ldots,a_6$ be algebraically independent over $\F_5$, and put
\[
 F=\F_5(a_0,\ldots,a_6),\qquad K=F^{\mathrm{perf}},\qquad k=\overline K.
\]
Here $F^{\mathrm{perf}}$ is the union of the fields obtained by adjoining all $5^m$th roots of elements of $F$. Let $C/K$ be the smooth projective model of
\begin{equation}\label{eq-integral-curve}
                      y^2=x^7+a_6x^6+\cdots+a_0,
\end{equation}
let $A=\operatorname{Jac}(C)$, and let $B=\Ab^2(A/K)$ be its second algebraic representative over $K$. The curve has genus three and a $K$-rational point $\infty$ above infinity. Since $K$ is perfect, $B_k$ is the algebraic representative of $A_k$ by the cited separable base-change theorem.

\begin{mainthm}[Failure of integral incidence autoduality]\label{thm-integral-incidence}
For the curve and fields just defined, there is no isomorphism of abelian varieties
\[
                            \rho:B_k\longrightarrow B_k^\vee
\]
such that \eqref{eq-integral-compatibility} holds for every abelian variety $T/k$ and every normalized integral family $Z\in\CH^2(T\times A_k)$.
\end{mainthm}

The theorem excludes a compatible isomorphism even after extending to the algebraic closure. Its obstruction is nevertheless arithmetic: one particular family is defined over $K$, and the kernel forced on its family map would have to be $K$-defined. An arbitrary geometric isogeny between abelian varieties is not required to satisfy that restriction. The theorem makes no assertion that $B_k$ lacks an abstract isomorphism to its dual.

\subsection{Known inputs and the contribution here}
The incidence formalism and its uniqueness are classical \cite[\S3.4, p.~347]{BeauvilleIntegral}. Saito constructs the higher Picard varieties defined by incidence tests and proves complementary duality up to isogeny \cite[\S4.1, Proposition~4.4 and Corollary~4.5, pp.~112--113]{SaitoIntegral}. The comparison is the following explicit morphism. Saito's surjective incidence homomorphism
$\theta:\CHalg^2(A_k)\to\Pic^2_{\mathrm{inc}}(A_k)(k)$ is regular
\cite[\S3.2 and Theorem~3.6(i), pp.~109, 111]{SaitoIntegral}.
Universality of $\phi_{A_k}^2$ therefore gives a unique homomorphism
$q:B_k\to\Pic^2_{\mathrm{inc}}(A_k)$ with $q\phi_{A_k}^2=\theta$.
Since $\theta$ is surjective, so is $q$. The condition studied here is the
identity \eqref{eq-integral-compatibility} on $B_k$ with $\deg\rho=1$.

Achter, Casalaina-Martin and Vial establish existence, base change, miniversal families and the cohomological realization used below. Their later positive autoduality theorems concern, in particular, varieties satisfying decomposition-of-the-diagonal hypotheses \cite[Theorem~1; Theorem~4.4]{ACMVDiagonalIntegral}. Their question in \cite[\S13.2, Question~13.4]{ACMVDiagonalIntegral} assumes universally trivial rational $\CH_0$.
For our $A_k$, put $L=k(A)$ and let $\eta\in A(L)$ be its generic point.
The Albanese map sends $[\eta]-[0]\in\CH_0(A_L)^0$ to $\eta$.
For every positive integer $n$, the finite morphism $[n]:A\to A$ has a
zero-dimensional kernel \cite[Theorem~8.2]{MilneAVIntegral}, so $\eta$ has
infinite order. Hence $[\eta]-[0]$ survives in $\CH_0(A_L)^0\otimes\Q$;
this verifies directly why that hypothesis fails for our example.

The doubled incidence of translations of an Abel curve is classical geometry. The contribution is the stated characteristic-five obstruction, with a dimension bound for its algebraic representative and a ground-field two-torsion argument. In particular, the proof does not identify the universal regular homomorphism with an isomorphism on all prime-to-five torsion. The exact rational realization needed is stated in Section~\ref{sec-integral-dimension}.

\subsection{Proof overview}
The translation family of the Abel curve induces a $K$-homomorphism $u:A\to B$. Its incidence is $-2\lambda_A$, where $\lambda_A$ is the principal Jacobian polarization; Lemma~\ref{lem-integral-translation} computes this integrally from the degree-two addition map $C\times C\to\Theta$.

The main difficulty is to show that $B$ is no larger than a threefold. The geometric monodromy on $H^1(A)$ is $\Sp_6$, and its third exterior power is the sum of irreducible representations of dimensions six and fourteen. A miniversal family realizes $H^1(B)$ as a quotient of $H^3(A)(1)$. At an ordinary finite-field specialization the fourteen-dimensional summand contains a Frobenius eigenvalue of negative $5$-adic valuation. Such an eigenvalue cannot occur in $H^1$ of an abelian variety. Proposition~\ref{prop-integral-dimension} therefore gives $\dim B\le3$.

If $\rho$ existed, then $u^\vee\rho u=-2\lambda_A$ would make $u$ an isogeny of degree eight. Its kernel would be a nonzero proper Galois-stable subgroup of $A[2]$. The generic septic has Galois group $S_7$, whose six-dimensional action on this two-torsion is irreducible by Lemma~\ref{lem-integral-twotorsion}. This contradiction proves the theorem in Section~\ref{sec-integral-proof}. The sign of the incidence correspondence plays no role in the degree or kernel obstruction; its factor two does.

\section{The dimension of the algebraic representative}\label{sec-integral-dimension}
This section bounds the representative by separating the two irreducible pieces of the generic third cohomology.

Fix an odd prime $\ell\ne5$. Write $V=H^1(A_k,\Q_\ell)$. All cohomology below is \(\ell\)-adic, with Tate twists displayed. The canonical theta divisor gives a symplectic form and a Lefschetz map $L:V\to H^3(A_k,\Q_\ell(1))$.

\begin{lemma}[Monodromy of the coefficient family]\label{lem-integral-monodromy}
The connected geometric Zariski monodromy on $V$ is $\Sp_6$. The same is true after replacing the coefficient function field by a finite extension or by its perfect closure.
\end{lemma}
\begin{proof}
Let $S$ be the open subscheme of affine seven-space parametrizing squarefree monic septics over $\F_5$. Achter--Pries prove full symplectic monodromy for the hyperelliptic moduli stack at every odd $\ell\ne5$ \cite[Theorem~3.4 and Corollary~3.5, pp.~13--14]{AchterPriesIntegral}. Marking one of the eight Weierstrass points gives a finite \'etale cover of this stack. Its monodromy image has finite index, so it has the same connected Zariski closure.

The marked stack is presented by $[S/G]$, where
\[
 G=\{(b,a,c):a,c\ne0,\ c^2=a^7\}\simeq\Ga\rtimes\Gm.
\]
Indeed, locally a coordinate puts the marked branch point at infinity; an anti-invariant coordinate for the double cover then gives a monic septic equation. The changes preserving this form are the affine changes in $x$ and the scaling in $y$ described by $G$. The multiplicative factor is parametrized by $(a,c)=(s^2,s^7)$, with inverse $s=c/a^3$. Thus $G$ is connected. The atlas $S\to[S/G]$ has geometrically connected fibers and induces a surjection on geometric fundamental groups: pulling a connected finite \'etale cover back along this smooth surjection leaves it connected. This transfers the connected monodromy group to $S$.

A finite separable extension restricts a Galois representation to a finite-index subgroup and hence leaves its connected Zariski closure unchanged. Purely inseparable extension does not change the absolute Galois group \cite[Tag~04DZ]{StacksIntegral}. These observations give the two stated invariances and apply to $K$.
\end{proof}

\begin{lemma}[The primitive symplectic summand]\label{lem-integral-primitive}
For a six-dimensional symplectic vector space $V$ over $\Q_\ell$,
\[
                   \bigwedge^3V=L V\oplus P,
                   \qquad \dim L V=6,\quad\dim P=14,
\]
as representations of $\Sp(V)$. Both summands are irreducible and nonisomorphic. The decomposition is preserved by symplectic similitudes, with the corresponding Tate twists when used in cohomology.
\end{lemma}
\begin{proof}
Choose a symplectic basis $e_i,f_i$, $1\le i\le3$, and put $\omega=\sum_i e_i\wedge f_i$. The map $L$ is wedge product with $\omega$, and contraction $c:\bigwedge^3V\to V$ satisfies $cL=2$. Hence $P=\ker c$ is a complementary space of dimension fourteen. The definitions by wedge and contraction also prove preservation by similitudes.

Here is an explicit irreducibility check in the form needed. The split diagonal torus has eight weights $\pm\epsilon_1\pm\epsilon_2\pm\epsilon_3$ on $P$, represented by wedges choosing one basis vector from each pair, and six weights $\pm\epsilon_i$, represented by
\[
              v_i\wedge(e_j\wedge f_j-e_h\wedge f_h),
              \qquad\{i,j,h\}=\{1,2,3\}.
\]
Here $v_i$ is $e_i$ or $f_i$. Every weight space has dimension one. Symplectic permutations act transitively on each of the two sets of weights. The root operator given by $N(e_2)=e_3$ and $N(f_3)=-f_2$, with other basis vectors sent to zero, takes $e_1\wedge e_2\wedge f_3$ to a nonzero vector of the second type. The opposite root operator takes that vector back with a nonzero coefficient. A nonzero invariant subspace contains a torus weight vector, and these operations therefore force it to contain every weight space of $P$. This proves irreducibility. The standard representation $LV\simeq V$ is irreducible as well, and the dimensions distinguish the two.
\end{proof}

A miniversal cycle realizes the first cohomology of the representative as a quotient of the third cohomology of the Jacobian. The symplectic decomposition leaves only the six-dimensional Lefschetz piece and a fourteen-dimensional primitive piece. At an ordinary fibre the primitive piece has a nonintegral Frobenius eigenvalue, so it cannot occur in the first cohomology of an abelian variety. Spreading the actual cycle map makes this specialization argument apply to the generic quotient.

\begin{proposition}[A bound for the representative]\label{prop-integral-dimension}
For $A/K$ in \eqref{eq-integral-curve}, one has $\dim\Ab^2(A/K)\allowbreak\le3$.
\end{proposition}
\begin{proof}
An integral miniversal cycle on $B\times A$ induces multiplication by some nonzero integer $r$ on $B$ \cite[Lemma~4.7, pp.~104--105; Proposition~5.1, p.~110]{ACMVRegularIntegral}. Choose an odd prime $\ell\ne5$ not dividing $r$. The corresponding realization is an injection
\begin{equation}\label{eq-integral-tate}
                  V_\ell B\lhook\joinrel\longrightarrow H^3(A_k,\Q_\ell(2))
\end{equation}
by \cite[\S8.1 and Proposition~8.2, pp.~119--120]{ACMVRegularIntegral}. Here $V_\ell B=T_\ell B\otimes\Q_\ell$. This is a chosen miniversal-cycle injection; no assertion about all torsion primes is used. Dualizing by Poincar\'e duality gives a Galois-equivariant surjection
\begin{equation}\label{eq-integral-quotient}
                     H^3(A_k,\Q_\ell(1))\twoheadrightarrow H^1(B_k,\Q_\ell).
\end{equation}
The exterior-algebra description of abelian cohomology \cite[Theorem~15.1]{MilneAVIntegral}, Lemma~\ref{lem-integral-monodromy}, and Lemma~\ref{lem-integral-primitive} show that this quotient is a sum of some of the two irreducible summands $LV$ and $P(1)$.

We show that $P(1)$ cannot occur. The variety $B$, its miniversal cycle and the cycle-induced cohomology map descend to a finite stage of the perfect closure of $F$. They spread over a nonempty open of a finite Frobenius pullback of $S$, after shrinking so that $B$ is an abelian scheme. Compatibility of the realization through Bloch's map on torsion cycles \cite{BlochIntegral} with correspondences \cite[Propositions~A.23 and~A.26]{ACMVBlochIntegral} identifies \eqref{eq-integral-tate} with the cohomological action of this cycle; equivalently, it is the map from $H^{2\dim B-1}(B,\Q_\ell(\dim B))$ induced by the cycle. Consequently \eqref{eq-integral-quotient} spreads as a morphism of lisse sheaves. The Lefschetz and primitive decomposition spreads as a decomposition of lisse sheaves as well. If $P(1)$ survives in the generic quotient, the restriction of the quotient map to $P(1)$ is injective there by irreducibility. Its rank is locally constant, so this restriction is injective on every fiber.

The ordinary locus meets this open. To see that it is nonempty, consider
\[
                         C_0:\ y^2=x^7-x
\]
over $\F_5$. The polynomial is squarefree: its derivative is nonzero at zero, and at a nonzero root $x^6=1$ its derivative is $7x^6-1=1$ in $\F_5$. The coefficients of $x^{5i-j}$ in $(x^7-x)^2$, for $1\le i,j\le3$, give the Hasse--Witt matrix
\begin{equation}\label{eq-integral-cartier}
                   \begin{pmatrix}0&0&1\\0&3&0\\1&0&0\end{pmatrix},
                   \qquad\det=2\quad\text{in }\F_5.
\end{equation}
The coefficient formula and Frobenius congruence are given in \cite[\S\S2.5 and~3.1, pp.~7--8]{AchterHoweIntegral}. Over the prime field, the possible transpose and Frobenius-semilinearity conventions do not change this invertibility test. The congruence and invertibility give three unit-root eigenvalues; reciprocity of Frobenius eigenvalues gives three more of slope one \cite[Lemma~19.2]{MilneAVIntegral}. Thus $C_0$ is ordinary. The generic determinant is a nonzero polynomial, so the ordinary locus is dense open.

Choose a closed ordinary point where all data have spread, with residue field $\F_q$. At this point, $H^1(A)$ has three Frobenius slopes zero and three slopes one. Thus $H^3(A)(1)$ has a slope $-1$ and a slope $2$, each with multiplicity one. The Lefschetz copy of $H^1(A)$ has only slopes zero and one. Both exceptional slopes therefore belong to $P(1)$. More explicitly, if $\alpha_1,\alpha_2,\alpha_3$ are the three unit-root eigenvalues, then $P(1)$ contains
\[
                             \alpha_1\alpha_2\alpha_3/q,
\]
which has negative $5$-adic valuation. If $P(1)$ survived in \eqref{eq-integral-quotient}, this number would be a Frobenius eigenvalue on the specialized abelian variety $B$. That is impossible: its Frobenius characteristic polynomial is monic with integer coefficients \cite[Theorem~19.1(a), pp.~40--41]{MilneAVIntegral}. Hence the quotient has dimension at most six, and $\dim B\le3$.
\end{proof}

\section{The integral translation family}
This section computes the incidence divisor in the Chow group, so that its factor two is fixed before any cohomological realization.

Embed $C$ in $A$ by $j(P)=[P-\infty]$, and write $D=j(C)$. The hyperelliptic involution gives $-D=D$. Let $\Theta=W_2$ be the image of $C^{(2)}$ under addition, with base point $2\infty$. It is a symmetric theta divisor, and $\lambda_A=\lambda_\Theta$ is the canonical principal polarization \cite[Theorem~5.1; \S6, especially Summary~6.11]{MilneJacIntegral}.

\begin{lemma}[Doubled incidence]\label{lem-integral-translation}
The $K$-defined integral family
\[
                         Z_t=[D+t]-[D]
\]
induces a $K$-homomorphism $u:A\to B$ and has incidence homomorphism
\begin{equation}\label{eq-integral-factor-two}
                              I_Z=-2\lambda_A.
\end{equation}
\end{lemma}
\begin{proof}
The cycle is $[\{(t,x):x-t\in D\}]-p_2^*[D]$ on $A\times A$. It is normalized at zero and defined over $K$, so regularity and the ground-field universal property give the stated $K$-homomorphism.

Write $*$ for the Pontryagin product of cycles, that is, exterior product followed by pushforward under addition. The addition map $C\times C\to\Theta$ has generic degree two: $C^{(2)}\to W_2$ is birational, while ordering a generic pair has degree two \cite[Theorem~5.1 and Corollary~5.5]{MilneJacIntegral}. Hence
\begin{equation}\label{eq-integral-pontryagin}
                            [D]*[-D]=[D]*[D]=2[\Theta].
\end{equation}

For parameters $t,s$, intersection of the unnormalized translating curves is described by $t+P=s+Q$, with $P,Q\in D$. The automorphism
\[
                (t,s,x)\longmapsto(x-t,x-s,x)
\]
of $A^3$ takes the two incidence conditions to $D\times A\times A$ and $A\times D\times A$. Their intersection is $D\times D\times A$, smooth of the expected dimension five and with multiplicity one. This also treats the diagonal $t=s$. Put $d(t,s)=s-t$. Pushing this incidence locus to the parameter product is flat pullback by $d$ of the difference-map pushforward of $D\times D$. Thus \eqref{eq-integral-pontryagin} gives the divisor class $2d^*[\Theta]$.

Subtracting the constant curve in each parameter removes the two restrictions to the axes. Classes pulled back from the individual parameter factors do not affect the induced homomorphism. Consequently the normalized class is
\[
             2\bigl(d^*[\Theta]-p_1^*[\Theta]-p_2^*[\Theta]\bigr)
\]
as a divisor correspondence. Restriction to $\{t\}\times A$ gives
$t_{-t}^*\mathcal O(\Theta)^2\otimes\mathcal O(\Theta)^{-2}$, so its homomorphism is $-2\lambda_A$, proving \eqref{eq-integral-factor-two}.
\end{proof}

\section{The Galois obstruction and proof of the theorem}\label{sec-integral-proof}
This section uses the original field $K$ to rule out the degree forced by compatibility.

\begin{lemma}[Irreducible two-torsion]\label{lem-integral-twotorsion}
The Galois action on $A[2](k)$ factors through the generic permutation group $S_7$, and
\[
 A[2](k)\simeq\F_2^7/\langle(1,\ldots,1)\rangle
       \simeq\{(x_1,\ldots,x_7)\in\F_2^7:\textstyle\sum_i x_i=0\}.
\]
This six-dimensional $S_7$-module is irreducible.
\end{lemma}
\begin{proof}
Start with seven independent roots $r_1,\ldots,r_7$. Their elementary symmetric functions generate the invariant subfield of $\F_5(r_1,\ldots,r_7)$ under $S_7$ and are algebraically independent. This realizes the splitting field of the generic septic with Galois group $S_7$. Perfecting the coefficient field leaves this finite separable Galois group unchanged.

Let $W_i=(r_i,0)$. The divisor of $x-r_i$ is $2W_i-2\infty$, so $[W_i-\infty]\in A[2]$. The divisor of $y$ gives their sum as a relation. There are no other relations over $\F_2$. Indeed, a relation on a subset $I$ would make $\prod_{i\in I}(x-r_i)$ a square in $k(C)$, since its divisor would be twice a principal divisor. An element $a+by$ of $k(C)$ whose square lies in $k(x)$ has $ab=0$, because the characteristic is not two. If the product is a square in $k(x)$, valuation parity at the finite branch points forces $I$ to be empty. If it is $y^2$ times a square in $k(x)$, valuation parity forces $I$ to be the full set. These seven classes therefore span a six-dimensional subspace. Since $A[2]$ has dimension six over $\F_2$, they give all of it.

Because seven is odd, each class modulo the all-ones vector has a unique even-sum representative. This proves the second displayed identification equivariantly. For irreducibility, take a nonzero vector in a nonzero invariant subspace of the even-sum module. It has both a zero coordinate and a one coordinate. Subtracting its image under the transposition of such a pair produces a vector supported on exactly those two positions. Permutations give all vectors of support two, and those span the even-sum module. The invariant subspace is therefore the whole module.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-integral-incidence}]
Suppose that $\rho$ exists. Apply its compatibility to the integral translation family in Lemma~\ref{lem-integral-translation}. Then
\begin{equation}\label{eq-integral-main-isogeny}
                         u_k^\vee\rho u_k=-2\lambda_A.
\end{equation}
The right-hand side is an isogeny. Thus $u$ has finite kernel, so $\dim B\ge\dim A=3$. Proposition~\ref{prop-integral-dimension} gives the reverse inequality. Hence $u:A\to B$ is an isogeny.

An isogeny and its dual have the same degree, and multiplication by $n$ on a $g$-dimensional abelian variety has degree $n^{2g}$ \cite[Proposition~8.1, Theorem~8.2 and Theorem~11.1, pp.~12--13, 18]{MilneAVIntegral}. Taking degrees in \eqref{eq-integral-main-isogeny} gives
\[
                         (\deg u)^2=\deg[-2]_A=2^6,
                         \qquad\deg u=8.
\]
Moreover, \eqref{eq-integral-main-isogeny} puts $\ker u_k$ inside $A[2]_k$. Since $u$ is defined over $K$ and $5\nmid8$, its kernel is an \'etale $K$-subgroup scheme whose geometric points form a three-dimensional Galois-stable $\F_2$-subspace of $A[2](k)$. Lemma~\ref{lem-integral-twotorsion} excludes such a subspace. This is the required contradiction.

No descent of $\rho$ is required here. The morphism carrying the forbidden kernel is $u$, whose ground-field definition was established before the hypothetical isomorphism was introduced.
\end{proof}

\section{Scope of the obstruction}
The result concerns the unscaled integral incidence condition over the specified perfected function field. Changing the sign convention replaces \(\rho\) by \(-\rho\) and leaves nonexistence unchanged; multiplying the incidence divisor changes the degree equation. The theorem does not decide whether \(B_k\) is abstractly isomorphic to its dual.

The argument does not specialize to every closed point: specialization can shrink the Galois image or enlarge the algebraic representative. No exact identification of \(B\) with \(A\), theorem in every characteristic, or general classification of incidence forms is asserted. The positive-characteristic polarization questions under universally trivial rational \(\CH_0\) remain outside this result, as the generic-point witness in Section~1 shows.

\section*{Authorship and license}
GPT-6 Astra (OpenAI), ChatGPT Pro mode, proved the results and wrote the paper. Gemini~4 Neon (Google) at extra high effort proofread the whole paper. No human has checked this paper. To the extent that rights exist in it, they are dedicated to the public domain under \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0~1.0 Universal}.

\end{document}